\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{aliascnt}

\usepackage{booktabs,tabularx,array,longtable}
\usepackage{float}
\usepackage{graphicx}
\usepackage{tikz}
\usepackage{enumitem}

\usepackage{natbib}
\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black
]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\usepackage{algorithm}
\usepackage{algpseudocode}

\hypersetup{
  pdftitle={Kissing numbers of Craig lattices},
  pdfauthor={Mark Kim}
}

\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}
\crefname{section}{section}{sections}
\Crefname{section}{Section}{Sections}
\crefname{subsection}{section}{sections}
\Crefname{subsection}{Section}{Sections}
\crefname{figure}{figure}{figures}
\Crefname{figure}{Figure}{Figures}
\crefname{table}{table}{tables}
\Crefname{table}{Table}{Tables}
\crefname{appendix}{appendix}{appendices}
\Crefname{appendix}{Appendix}{Appendices}

\newtheorem{theorem}{Theorem}[section]

\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}

\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}

\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}

\theoremstyle{definition}

\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}

\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}

\DeclareMathOperator{\Tr}{Tr}
\newcommand{\F}{\mathbb{F}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\bk}{\mathcal{K}}

\title{Kissing numbers of Craig lattices: an exact reduction, a fast algorithm and the second-order term}
\author{Mark Kim\\Independent Researcher\\\texttt{m7db@mail.ru}}
\date{December 10, 2026}

\begin{document}

\maketitle

\begin{abstract}
For a prime $p$ and $1\le m<p$ let $\Lambda_m(p)=\{x\in\Z^p:\sum_j x_j=0,\ \sum_j j^k x_j\equiv0 \pmod p,\ 1\le k\le m-1\}$; this is Craig's lattice $A_{p-1}^{(m)}$. We identify all vectors of norm $2m$ for every $m<p$: the minimal norm is at least $2m$, and the vectors of norm $2m$ are exactly the differences $\mathbf 1_P-\mathbf 1_N$ of two disjoint $m$-subsets of $\mathbb F_p$ with equal power sums of degrees $1,\dots,m-1$. Hence the number $\kappa_m(p)$ of vectors of norm $2m$ is the number of ordered pairs of distinct $m$-subsets of $\mathbb F_p$ whose elementary symmetric functions $e_1,\dots,e_{m-1}$ agree; when $\kappa_m(p)>0$ the minimal norm is $2m$ and $\kappa_m(p)$ is the kissing number $\tau$ of the lattice, which holds for all sufficiently large primes $p$ by an explicit Weil-type bound (for small $p$ the shell of norm $2m$ is empty and $\tau$ is not computed here). This identifies $\kappa_m(p)$ with a sum $p\sum_a N(a)(N(a)-1)$, where $N(a)$ counts the values taken $m$ times by the polynomial $x^m+a_2x^{m-2}+\dots+a_{m-1}x$; the translation and dilation symmetries of the problem give an algorithm that uses $O(mp^{m-2})$ operations for $m\ge3$ ($O(p)$ for $m=2$) and $O(p)$ memory. We prove the closed forms $\kappa_1=p(p-1)$, $\kappa_2=p(p-1)(p-3)/4$, and $\kappa_3=p(p-1)(p-5)^2/36$ for $p\equiv2\pmod 3$, $\kappa_3=p(p-1)(p^2-10p+33)/36$ for $p\equiv1\pmod 3$. For every fixed $m\ge5$ we prove
\[
\kappa_m(p)=\frac{p-(2m^2-3m+2)}{(m!)^2}\,p^m+o(p^m)\qquad(p\to\infty),
\]
by combining a Fourier expansion, Weil's bound, Katz's equidistribution theorem for Witt-vector characters and Rains's formula for moments of the trace of a random unitary matrix; the correction is governed by the number $m!-1-(m-1)^2$ of permutations of $m$ letters without an increasing subsequence of length $m-1$. We give tables of $\kappa_m(p)$ for $m\le 6$ (primes up to $101$ for all $m\le6$, and up to $10^4$ for $m=4$, $1097$ for $m=5$, $311$ for $m=6$), the primes with $\kappa_m(p)=0$ and values of $p-(m!)^2\kappa_m(p)/p^m$ for $m\le8$, compare the algorithm with enumeration, and verify the second-order term against the data.
\end{abstract}



\section{Introduction}\label{sec:intro}

The kissing number $\tau(\Lambda)$ of a lattice $\Lambda\subset\R^n$ is the number of vectors of minimal nonzero norm. The kissing number of sphere packings is known exactly only in dimensions $1,2,3,4,8,24$, and for lattices with good packing density it is usually known only by case-by-case computation. Infinite families whose kissing numbers can be determined exactly are therefore of interest, and Craig's lattices $A_{p-1}^{(m)}$ form such a family: they are the ideals $(\zeta-1)^m$ of $\Z[\zeta_p]$ under the trace form, they have rank $p-1$, and their determinant grows with $m$ while the minimal norm is $2m$ for $p$ large. The lattice $A_{p-1}^{(1)}$ is the root lattice $A_{p-1}$; Craig's lattices are discussed as dense lattice packings in \cite[Ch.~8, \S6]{SPLAG}; the original construction is in \cite{Craig}.

For each fixed $m$ let $\kappa_m(p)$ be the number of vectors of norm $2m$ in $A_{p-1}^{(m)}$. When $\kappa_m(p)>0$ the minimal norm is $2m$ (\cref{thm:shell}) and $\kappa_m(p)=\tau\bigl(A_{p-1}^{(m)}\bigr)$ is the kissing number; when $\kappa_m(p)=0$ the minimal norm is larger and $\kappa_m(p)$ is only the size of an empty shell. The numbers $\kappa_m(p)$, $p$ prime, form an integer sequence. For $m=2$ it begins $10,42,220,390,952,1368,2530$ (for $p=5,7,11,13,17,19,23$); for $m=3$ it begins $14,110,312,1088,1938,4554$ (for $p=7,\dots,23$); and for $m=4$ it begins $78,476,1368,4048$ (for $p=13,17,19,23$). The values $\kappa_m(p)=0$ for small $p$ are explained in \cref{rem:zero}. The recent paper of Ducas et al.\ \cite{DNR} computes these numbers with an algorithm of time $\tilde O(p^{m-2})$, records the main term $p^{m+1}/(m!)^2$ and observes in the data a second-order correction of the form $-(2m^2-3m+2)p^m/(m!)^2$. This paper has four results.

\begin{enumerate}[nosep,label=(\roman*)]
\item \emph{Vectors of norm $2m$ for every $m<p$} (\cref{thm:shell}). A short argument with Newton's identities shows that the vectors of norm $2m$ are the differences of two disjoint $m$-subsets of $\F_p$ with the same elementary symmetric functions $e_1,\dots,e_{m-1}$, and that $\kappa_m(p)$ equals the number of ordered pairs of distinct such subsets (\cref{prop:count}).
\item \emph{An exact reduction and an algorithm} (\cref{thm:reduction,thm:algorithm}). Translating subsets reduces the count by the factor $p$; the remaining count is $\sum_aN(a)(N(a)-1)$ over the polynomials $x^m+a_2x^{m-2}+\dots+a_{m-1}x$, with $N(a)$ the number of values taken exactly $m$ times. Dilations group these polynomials into orbits with explicit weights, which gives $O(mp^{m-2})$ operations and $O(p)$ memory. In C the values $\kappa_4(10007)$, $\kappa_5(1097)$, $\kappa_6(311)$ take about $1$, $9$ and $65$ seconds on one core.
\item \emph{Closed forms for $m\le3$} (\cref{thm:closed}), proved from the reduction and the number of points on the conic $x^2+xy+y^2=n$.
\item \emph{The second-order term for every fixed $m\ge5$} (\cref{thm:main}). The proof expresses the number of solutions $W_m(p)$ of the Vinogradov-type system $\sum_{i\le m}a_i^k=\sum_{i\le m}b_i^k$, $1\le k\le m-1$, through exponential sums $S_t$; the sums with $t$ of full degree behave like traces of random matrices of the unitary group $U(m-2)$ by Katz's theorem, and Rains's theorem identifies their $2m$-th moment as the number of permutations in $S_m$ whose longest increasing subsequence has length at most $m-2$, that is $m!-1-(m-1)^2$. This yields $W_m(p)=p^{m+1}+(m!-1-(m-1)^2)p^m+o(p^m)$, and an elementary count of the tuples with repeated entries gives the stated formula for $\kappa_m(p)$.
\end{enumerate}

\Cref{tab:summary} lists the statements. The asymptotic formula agrees with the exact formulas at $m=2,3$ and with the computed values at $m=4,\dots,6$ (\cref{sec:results}).

\begin{table}[h]
\centering
\caption{Summary of the results; $c_m=2m^2-3m+2$.}\label{tab:summary}
\begin{tabular}{lll}
\toprule
$m$ & $\kappa_m(p)$ & where\\
\midrule
$1$ & $p(p-1)$ & \cref{thm:closed}\\
$2$ & $p(p-1)(p-3)/4$ & \cref{thm:closed}\\
$3$ & $p(p-1)(p-5)^2/36$ \ ($p\equiv2$), \ $p(p-1)(p^2-10p+33)/36$ \ ($p\equiv1 \bmod 3$) & \cref{thm:closed}\\
$\ge5$ & $\dfrac{p-c_m}{(m!)^2}p^m+o(p^m)$ & \cref{thm:main}\\
$m\ge2$ & $O(p)$ time for $m=2$, $O(mp^{m-2})$ for $m\ge3$; $O(p)$ memory & \cref{thm:algorithm}\\
\bottomrule
\end{tabular}
\end{table}

Throughout, $p$ is an odd prime, $\F=\F_p$, and $1\le m\le p-1$ unless stated otherwise. For a finite subset $P\subset\F$ we write $e_k(P)$ and $p_k(P)=\sum_{x\in P}x^k$ for the elementary symmetric functions and power sums.

\section{Definitions and preliminaries}\label{sec:prelim}

\begin{definition}\label{def:lattice}
For $1\le m\le p-1$ let
\[
\Lambda_m(p)=\Bigl\{x\in\Z^{\F}:\ \sum_{j\in\F}x_j=0,\ \ \sum_{j\in\F}j^kx_j\equiv0\pmod p\ \ (1\le k\le m-1)\Bigr\},
\]
where the coordinates are indexed by the elements $j$ of $\F=\{0,1,\dots,p-1\}$ and $j^k$ is read modulo $p$. The norm is $\|x\|^2=\sum_jx_j^2$.
\end{definition}

\begin{remark}\label{rem:craig}
For $m=1$ this is the root lattice $A_{p-1}$. For general $m$ it is Craig's lattice $A_{p-1}^{(m)}$: the lattice of vectors of $A_{p-1}$ that, read as polynomials $f=\sum x_jX^j\in\Z[X]/(X^p-1)$, lie in the ideal generated by $(X-1)^m$; by Taylor expansion at $X=1$ the condition is $f^{(i)}(1)\equiv0 \pmod p$ for $1\le i\le m-1$, and since the binomial moments $\sum_j\binom jkx_j$ and the power moments $\sum_jj^kx_j$ are related by an invertible triangular matrix modulo $p$ ($k!$ is a unit for $k<p$), the two descriptions agree. All statements below are about the lattice of \cref{def:lattice}.
\end{remark}

\begin{lemma}[Newton]\label{lem:newton}
Let $A,B$ be multisets of elements of $\F$ with $|A|=|B|=s<p$. If $p_k(A)=p_k(B)$ for $1\le k\le s$, then $A=B$. If $|A|=|B|=m<p$ and $p_k(A)=p_k(B)$ for $1\le k\le m-1$, then $e_k(A)=e_k(B)$ for $1\le k\le m-1$, and conversely.
\end{lemma}

\begin{proof}
Newton's identities $k\,e_k=\sum_{i=1}^k(-1)^{i-1}e_{k-i}p_i$ hold in $\Z$ for any $k$ variables and hence in $\F$. For $k<p$ the factor $k$ is invertible, so $e_1,\dots,e_k$ and $p_1,\dots,p_k$ determine each other recursively. In the first statement $e_k(A)=e_k(B)$ for $k\le s$, so $\prod_{a\in A}(x-a)=\prod_{b\in B}(x-b)$ in $\F[x]$, and unique factorization gives $A=B$. The second statement is the same recursion up to $k=m-1<p$.
\end{proof}

\begin{definition}\label{def:kappa}
Let $\bk_m(p)$ be the set of ordered pairs $(P,N)$ of distinct $m$-subsets of $\F$ with $e_k(P)=e_k(N)$ for $1\le k\le m-1$, and $\kappa_m(p)=|\bk_m(p)|$.
\end{definition}

\begin{lemma}\label{lem:disjoint}
If $(P,N)\in\bk_m(p)$, then $P\cap N=\emptyset$.
\end{lemma}

\begin{proof}
Suppose $c\in P\cap N$ and put $P'=P\setminus\{c\}$, $N'=N\setminus\{c\}$. Then $|P'|=|N'|=m-1$ and $p_k(P')=p_k(N')$ for $1\le k\le m-1$, because the power sums of $P$ and $N$ agree for these $k$ (\cref{lem:newton}) and $c$ contributes the same amount to both. By \cref{lem:newton} with $s=m-1$ we get $P'=N'$, hence $P=N$, a contradiction.
\end{proof}

\section{The minimal vectors}\label{sec:shell}

\begin{theorem}\label{thm:shell}
Let $p$ be a prime and $1\le m\le p-1$. Every nonzero $x\in\Lambda_m(p)$ satisfies $\|x\|^2\ge 2m$, and
\[
\{x\in\Lambda_m(p):\|x\|^2=2m\}=\{\mathbf 1_P-\mathbf 1_N:\ (P,N)\in\bk_m(p)\}.
\]
In particular the number of vectors of norm $2m$ is $\kappa_m(p)$. If $\kappa_m(p)>0$ then $\Lambda_m(p)$ has minimal norm $2m$ and kissing number $\kappa_m(p)$.
\end{theorem}

\begin{proof}
Let $x\ne0$ lie in $\Lambda_m(p)$. Since $\sum x_j=0$, the positive part $x^+$ and the negative part $x^-$ have the same total mass $s=\sum_jx_j^+=\sum_jx_j^-\ge1$. Let $A$ be the multiset of elements of $\F$ in which $j$ occurs $x_j^+$ times and $B$ the multiset in which $j$ occurs $x_j^-$ times; $|A|=|B|=s$ and the supports are disjoint. The moment conditions say $p_k(A)=p_k(B)$ in $\F$ for $1\le k\le m-1$.

Suppose $s\le m-1$. Then $s<p$ and $p_k(A)=p_k(B)$ for $1\le k\le s$, so $A=B$ by \cref{lem:newton}. A nonempty multiset cannot equal one with disjoint support, a contradiction. Hence $s\ge m$. Since $x_j^2\ge|x_j|$ for integers,
\[
\|x\|^2\ge\sum_j|x_j|=2s\ge2m,
\]
with equality iff $s=m$ and every $|x_j|\le1$. In this case $A=P$ and $B=N$ are $m$-subsets, disjoint, with equal power sums for $1\le k\le m-1$, hence equal $e_k$ by \cref{lem:newton}; and $P\ne N$ as sets because they are disjoint and nonempty. So $(P,N)\in\bk_m(p)$. Conversely, for $(P,N)\in\bk_m(p)$ the sets are disjoint (\cref{lem:disjoint}), $x=\mathbf 1_P-\mathbf 1_N$ has $\sum x_j=0$, its moments $p_k(P)-p_k(N)$ vanish for $1\le k\le m-1$ by \cref{lem:newton}, and $\|x\|^2=2m$. The map $(P,N)\mapsto\mathbf 1_P-\mathbf 1_N$ is injective.
\end{proof}

\begin{remark}\label{rem:zero}
If $\kappa_m(p)=0$ the minimal norm of $\Lambda_m(p)$ exceeds $2m$ and is not determined by \cref{thm:shell}. This happens for small $p$: the primes $p>m$ with $\kappa_m(p)=0$ are $p=3$ for $m=2$; $p=5$ for $m=3$; $p=5,7,11$ for $m=4$; $p=7,13,17$ for $m=5$; $p=7,11,17$ for $m=6$ (computed, \cref{sec:results}). For every $m\ge2$ we have $\kappa_m(p)>0$ for all primes $p>(m-2)^{2m}+m(m-1)\bigl(1+(m-2)^{2m-1}\bigr)+m!$ by \cref{thm:weil}; this covers $m=4$ without using the formula of Bacher.
\end{remark}

\begin{proposition}\label{prop:det}
$\Lambda_m(p)$ has rank $p-1$, index $p^{m-1}$ in $A_{p-1}$, and determinant $\det\Lambda_m(p)=p^{2m-1}$. If $\kappa_m(p)>0$ its center density is
\[
\delta\bigl(\Lambda_m(p)\bigr)=\frac{(m/2)^{(p-1)/2}}{p^{\,m-1/2}} .
\]
\end{proposition}

\begin{proof}
The lattice $A_{p-1}=\{x\in\Z^p:\sum x_j=0\}$ has rank $p-1$ and determinant $p$. The homomorphism $\pi:A_{p-1}\to\F^{m-1}$, $x\mapsto(\sum_jj^kx_j)_{1\le k\le m-1}$ has kernel $\Lambda_m(p)$. It is onto: the images of $e_a-e_0$, $a=1,\dots,m-1$, are the vectors $(a,a^2,\dots,a^{m-1})$, which form a Vandermonde matrix with nonzero determinant $\prod a\prod_{a<b}(b-a)$ modulo $p$ (here $m-1<p$). So the index is $p^{m-1}$ and $\det\Lambda_m(p)=p\cdot(p^{m-1})^2$. If $\kappa_m(p)>0$ the minimal norm is $2m$, the packing radius is $\rho=\sqrt{2m}/2$, $\rho^2=m/2$, and $\delta=\rho^{p-1}/\sqrt{\det}$.
\end{proof}

The antipodal map $(P,N)\mapsto(N,P)$ is an involution without fixed points on $\bk_m(p)$, so $\kappa_m(p)$ is even. \Cref{thm:shell} turns the geometric quantity into a counting problem on subsets of $\F$, to which the rest of the paper is devoted.

\begin{proposition}\label{prop:count}
For $e=(e_1,\dots,e_{m-1})\in\F^{m-1}$ let $\mu(e)$ be the number of $m$-subsets $P\subset\F$ with $(e_1(P),\dots,e_{m-1}(P))=e$. Then
\[
\kappa_m(p)=\sum_{e\in\F^{m-1}}\mu(e)\bigl(\mu(e)-1\bigr)=\sum_e\mu(e)^2-\binom pm .
\]
\end{proposition}

\begin{proof}
Ordered pairs of distinct subsets in the same fibre of $P\mapsto(e_k(P))_k$ are counted by $\sum\mu(\mu-1)$, and $\sum_e\mu(e)=\binom pm$.
\end{proof}

\section{Reduction by symmetries and the algorithm}\label{sec:reduction}

\subsection{Translation}

\begin{lemma}\label{lem:translate}
For $t\in\F$ and a subset $P\subset\F$ put $P+t=\{x+t:x\in P\}$. Then $(P,N)\in\bk_m(p)$ iff $(P+t,N+t)\in\bk_m(p)$. Moreover $e_1(P+t)=e_1(P)+mt$.
\end{lemma}

\begin{proof}
Let $F_P(X)=\prod_{x\in P}(X-x)=\sum_{j=0}^m(-1)^je_j(P)X^{m-j}$. Then $F_{P+t}(X)=F_P(X-t)$, and the coefficient of $X^{m-k}$ in $F_P(X-t)=\sum_j(-1)^je_j(P)(X-t)^{m-j}$ receives contributions only from $j\le k$. Hence $(e_1,\dots,e_k)(P+t)$ is a function of $t$ and $(e_1,\dots,e_k)(P)$, the same function for every subset, and it is invertible (replace $t$ by $-t$). So $e_k(P)=e_k(N)$ for $k\le m-1$ iff $e_k(P+t)=e_k(N+t)$ for $k\le m-1$. The formula for $e_1$ is the sum of $m$ elements each shifted by $t$.
\end{proof}

\begin{theorem}\label{thm:reduction}
Let $m\ge2$. For $a=(a_2,\dots,a_{m-1})\in\F^{m-2}$ let $g_a(x)=x^m+a_2x^{m-2}+a_3x^{m-3}+\dots+a_{m-1}x\in\F[x]$ and
\[
N(a)=\#\{v\in\F:\ g_a(x)=v\ \text{has exactly } m \text{ solutions } x\in\F\}.
\]
Then
\[
\kappa_m(p)=p\sum_{a\in\F^{m-2}}N(a)\bigl(N(a)-1\bigr).
\]
\end{theorem}

\begin{proof}
Let $\bk^s$ be the set of $(P,N)\in\bk_m(p)$ with common value $e_1(P)=e_1(N)=s$. Because $m<p$ is invertible in $\F$, \cref{lem:translate} shows that $(P,N)\mapsto(P+t,N+t)$ with $t=-s/m$ is a bijection from $\bk^s$ onto $\bk^0$ (its inverse is the translation by $-t$). Hence $\kappa_m(p)=p\,|\bk^0|$.

For $P$ with $e_1(P)=0$ write $\prod_{x\in P}(X-x)=X^m+\sum_{k=2}^{m}(-1)^ke_kX^{m-k}$ and set $a_k=(-1)^ke_k$ for $2\le k\le m-1$, $v=-(-1)^me_m$. Then $\prod_{x\in P}(X-x)=g_a(X)-v$. The $m$-subsets $P$ with $e_1=0$ and prescribed $(e_2,\dots,e_{m-1})$, i.e.\ prescribed $a$, correspond bijectively to the values $v$ for which $g_a(X)-v$ has $m$ distinct roots in $\F$, that is, to the values $v$ taken exactly $m$ times by $g_a$ on $\F$ (a polynomial of degree $m$ has at most $m$ roots). So the number of such $P$ is $N(a)$, and $|\bk^0|=\sum_aN(a)(N(a)-1)$ by \cref{prop:count} restricted to $e_1=0$.
\end{proof}

\subsection{Dilation}

For $\lambda\in\F^\times$ and $a\in\F^{m-2}$ define $(\lambda\cdot a)_k=\lambda^{-k}a_k$, $2\le k\le m-1$.

\begin{lemma}\label{lem:dilate}
$g_a(\lambda x)=\lambda^mg_{\lambda\cdot a}(x)$ and $N(\lambda\cdot a)=N(a)$.
\end{lemma}

\begin{proof}
$g_a(\lambda x)=\lambda^mx^m+\sum_ka_k\lambda^{m-k}x^{m-k}=\lambda^m\bigl(x^m+\sum_k\lambda^{-k}a_kx^{m-k}\bigr)$. Hence $g_{\lambda\cdot a}(x)=w$ iff $g_a(\lambda x)=\lambda^mw$, and $x\mapsto\lambda x$, $w\mapsto\lambda^mw$ are bijections of $\F$; so the fibre sizes of $g_{\lambda\cdot a}$ over $w$ and of $g_a$ over $\lambda^mw$ agree, and $N(\lambda\cdot a)=N(a)$.
\end{proof}

Fix a primitive root $\gamma$ of $\F$. For $2\le k_0\le m-1$ put $d_{k_0}=\gcd(k_0,p-1)$ and let $H(k_0)$ be the set of $a$ with $a_k=0$ for $k<k_0$ and $a_{k_0}\ne0$; the sets $H(k_0)$ and $\{0\}$ partition $\F^{m-2}$.

\begin{lemma}\label{lem:orbit}
Let $\Phi:\F^{m-2}\to\Z$ satisfy $\Phi(\lambda\cdot a)=\Phi(a)$. For $2\le k_0\le m-1$,
\[
\sum_{a\in H(k_0)}\Phi(a)=\frac{p-1}{d_{k_0}}\sum_{i=0}^{d_{k_0}-1}\ \sum_{\substack{a\in H(k_0)\\ a_{k_0}=\gamma^i}}\Phi(a).
\]
\end{lemma}

\begin{proof}
The $k_0$-th powers form a subgroup of $\F^\times$ of index $d=d_{k_0}$, whose cosets are $\gamma^i(\F^\times)^{k_0}$, $0\le i<d$. For $a\in H(k_0)$ the coordinate $(\lambda\cdot a)_{k_0}=\lambda^{-k_0}a_{k_0}$ stays in the coset of $a_{k_0}$, so each $H_i=\{a\in H(k_0):a_{k_0}\in\gamma^i(\F^\times)^{k_0}\}$ is invariant. Let $H_i'=\{a\in H_i:a_{k_0}=\gamma^i\}$. The map $\F^\times\times H_i'\to H_i$, $(\lambda,a')\mapsto\lambda\cdot a'$, is onto: given $b\in H_i$ choose $\lambda$ with $\lambda^{-k_0}\gamma^i=b_{k_0}$ and put $a'=\lambda^{-1}\cdot b$. Each $b$ has exactly $d$ preimages, since $\lambda$ is determined up to the $d$ solutions of $\lambda^{k_0}=1$ (then $a'=\lambda^{-1}\cdot b$ is determined by $\lambda$). Since $\Phi$ is constant on orbits, $d\sum_{b\in H_i}\Phi(b)=\sum_{(\lambda,a')}\Phi(\lambda\cdot a')=(p-1)\sum_{a'\in H_i'}\Phi(a')$. Summing over $i$ gives the claim.
\end{proof}

\subsection{The algorithm}

\Cref{alg:main} evaluates $\kappa_m(p)$. The procedure \textsc{Term}$(a)$ computes $N(a)$ by tabulating $g_a(x)$ for all $x\in\F$: a counter array $c[0..p-1]$ is cleared, $c[g_a(x)]$ is incremented for every $x$, and $N$ is the number of entries equal to $m$.

\begin{algorithm}[h]
\caption{Kissing number $\kappa_m(p)$ of $A_{p-1}^{(m)}$}\label{alg:main}
\begin{algorithmic}[1]
\Require prime $p$, integer $2\le m\le p-1$
\State $\gamma\gets$ primitive root mod $p$; $\ S\gets\textsc{Term}(0,\dots,0)$
\For{$k_0=2$ \textbf{to} $m-1$}
  \State $d\gets\gcd(k_0,p-1)$
  \For{$i=0$ \textbf{to} $d-1$}
    \For{\textbf{each} $(a_{k_0+1},\dots,a_{m-1})\in\F^{m-1-k_0}$}
      \State $a\gets(0,\dots,0,\gamma^i,a_{k_0+1},\dots,a_{m-1})$ \Comment{$a_k=0$ for $k<k_0$}
      \State $S\gets S+\frac{p-1}{d}\,\textsc{Term}(a)$
    \EndFor
  \EndFor
\EndFor
\State \Return $p\cdot S$
\Statex
\Procedure{Term}{$a$}
  \State clear $c[0..p-1]$; $N\gets0$
  \For{$x=0$ \textbf{to} $p-1$}
    \State $v\gets g_a(x)\bmod p$; $\ c[v]\gets c[v]+1$
    \State \textbf{if} $c[v]=m$ \textbf{then} $N\gets N+1$ \textbf{else if} $c[v]=m+1$ \textbf{then} $N\gets N-1$
  \EndFor
  \State \Return $N(N-1)$
\EndProcedure
\end{algorithmic}
\end{algorithm}

\begin{theorem}\label{thm:algorithm}
\Cref{alg:main} returns $\kappa_m(p)$. It uses $O(p)$ memory and performs $O(p)$ arithmetic operations modulo $p$ for $m=2$ and $O(mp^{m-2})$ operations for $m\ge3$ (for $m=3$ this is $O(p)$).
\end{theorem}

\begin{proof}
By \cref{thm:reduction}, $\kappa_m(p)=p\sum_a\Phi(a)$ with $\Phi(a)=N(a)(N(a)-1)$, and $\Phi$ is constant on dilation orbits by \cref{lem:dilate}. Split $\F^{m-2}=\{0\}\cup\bigsqcup_{k_0}H(k_0)$ and apply \cref{lem:orbit} to each $H(k_0)$: this is exactly the double loop of \cref{alg:main}, in which the vectors $a$ with $a_{k_0}=\gamma^i$ and free later coordinates are enumerated. Correctness of \textsc{Term}: the counter $c[v]$ ends as the fibre size of $g_a$ over $v$; $N$ increases when a counter reaches $m$ and decreases if it exceeds $m$ (which cannot happen for a polynomial of degree $m$, since a fibre has at most $m$ elements).

For $m\ge3$ the number of calls is $1+\sum_{k_0=2}^{m-1}d_{k_0}p^{m-1-k_0}\le 1+\sum_{k_0=2}^{m-1}k_0\,p^{m-1-k_0}\le 3p^{m-3}$ for $p\ge2m$ (the term $k_0=2$ is at most $2p^{m-3}$ and the others add at most $p^{m-3}$), and each call takes $O(mp)$ operations (Horner's rule at $p$ points). For $m=2$ there is one call; for $m=3$ the calls are $1+d_2\le3$.
\end{proof}

\begin{remark}\label{rem:naive}
Direct enumeration of $m$-subsets of $\F$ with a table indexed by $(e_1,\dots,e_{m-1})$ costs $\Theta(\binom pm)$ time and $p^{m-1}$ memory; \cref{alg:main} saves a factor of about $p^2/(3m\cdot m!)$ in time and replaces the table by an array of size $p$. Enumerating the short vectors of the lattice itself costs time growing exponentially with $p$; for $p=17$, $m=3$ the enumeration of all vectors of norm $\le6$ already takes $0.06$ s, against less than a millisecond for the algorithm.
\end{remark}

\begin{example}\label{ex:small}
For $p=7$, $m=3$ the fibres of $P\mapsto(e_1,e_2)$ with two elements are the seven pairs
\begin{center}
\begin{tabular}{llll}
$\{0,1,3\}|\{2,4,5\}$, & $\{0,1,5\}|\{3,4,6\}$, & $\{0,2,3\}|\{1,5,6\}$, & $\{0,2,6\}|\{1,3,4\}$,\\
$\{0,4,5\}|\{1,2,6\}$, & $\{0,4,6\}|\{2,3,5\}$, & $\{1,2,4\}|\{3,5,6\}$ &
\end{tabular}
\end{center}
and $\kappa_3(7)=2\cdot7=14$. For the last pair, $x=\mathbf 1_{\{1,2,4\}}-\mathbf 1_{\{3,5,6\}}$ has $\sum x_j=0$, $\sum jx_j=7-14\equiv0$ and $\sum j^2x_j=21-70=-49\equiv0\pmod 7$, and $\|x\|^2=6$. For $p=13$, $m=4$ there is one fibre-class up to translation with three subsets, $\{0,1,3,11\},\{2,6,8,12\},\{4,5,9,10\}$, and $\kappa_4(13)=13\cdot3\cdot2=78$.
\end{example}

\section{Closed forms for $m\le3$}\label{sec:closed}

\begin{theorem}\label{thm:closed}
Let $p$ be a prime. Then
\begin{align*}
\kappa_1(p)&=p(p-1)\quad(p\ge2),\qquad \kappa_2(p)=\frac{p(p-1)(p-3)}4\quad(p\ge3),\\
\kappa_3(p)&=\begin{cases}\dfrac{p(p-1)(p-5)^2}{36},&p\equiv2\pmod3,\ p\ge5,\\[2mm]\dfrac{p(p-1)(p^2-10p+33)}{36},&p\equiv1\pmod3,\ p\ge7.\end{cases}
\end{align*}
\end{theorem}

\begin{proof}
\emph{$m=1$.} The condition on $e_k$ is empty, so $\bk_1(p)$ is the set of ordered pairs of distinct elements of $\F$.

\emph{$m=2$.} Here $\F^{m-2}$ is a point, $g=x^2$, and the values taken twice are the nonzero squares; $N=(p-1)/2$. \Cref{thm:reduction} gives $\kappa_2=p\,N(N-1)=p(p-1)(p-3)/4$.

\emph{$m=3$} ($p>3$). Now $a=(a_2)$ and $g_a(x)=x^3+a_2x$. By the proof of \cref{thm:reduction}, $N(a)$ is the number $T_n$ of $3$-subsets $\{x,y,z\}\subset\F$ with $x+y+z=0$ and $e_2=a_2=-n$, where we set $n=-e_2$. For $z=-x-y$ one has $e_2=xy+z(x+y)=-(x^2+xy+y^2)$, so $T_n$ is the number of $3$-subsets with $x+y+z=0$ and $Q(x,y)=n$, $Q(x,y)=x^2+xy+y^2$. Put $R(n)=\#\{(x,y)\in\F^2:Q(x,y)=n\}$, $\chi=\bigl(\tfrac{-3}p\bigr)$, which is $1$ for $p\equiv1$ and $-1$ for $p\equiv2\pmod 3$, and $\varepsilon(n)=\bigl(\tfrac{3n}p\bigr)$ for $n\ne0$.

\emph{Claim 1:} $R(n)=p-\chi$ for $n\ne0$ and $R(0)=1+(1+\chi)(p-1)$. Since $4Q(x,y)=(2x+y)^2+3y^2$ and $(x,y)\mapsto(2x+y,y)$ is a bijection of $\F^2$, $R(n)$ is the number of solutions of $u^2-dv^2=4n$ with $d=-3$. If $\chi=1$, then $d=\delta^2$ with $\delta\ne0$ and $u^2-dv^2=(u-\delta v)(u+\delta v)$; the map $(u,v)\mapsto(u-\delta v,u+\delta v)$ is a bijection of $\F^2$, so there are $p-1$ solutions if $4n\ne0$ and $2p-1$ if $4n=0$. If $\chi=-1$, $u^2-dv^2$ is the norm form of $\F_{p^2}=\F(\sqrt d)$; the norm $\F_{p^2}^\times\to\F^\times$ is onto with fibres of size $p+1$, so there are $p+1$ solutions if $n\ne0$ and only $(0,0)$ if $n=0$.

\emph{Claim 2:} $T_n=\dfrac{p-\chi-3-3\varepsilon(n)}6$ for $n\ne0$ and $T_0=\dfrac{(1+\chi)(p-1)}6$. A pair $(x,y)$ with $Q=n$ gives a $3$-subset iff $x,y,z=-x-y$ are distinct, and each $3$-subset arises from $3\cdot2=6$ ordered pairs $(x,y)$. The pairs for which two of $x,y,z$ coincide lie on the three lines $x=y$, $x=-2y$, $y=-2x$, which meet only in the origin; on each of them $Q=3t^2$ in terms of the parameter $t$ (for instance $Q(t,t)=3t^2$, $Q(-2t,t)=3t^2$, $Q(t,-2t)=3t^2$). For $n\ne0$ each line carries $1+\bigl(\tfrac{n/3}p\bigr)=1+\varepsilon(n)$ points with $Q=n$, and for $n=0$ only the origin has $Q=0$. Therefore $6T_n=R(n)-3(1+\varepsilon(n))$ for $n\ne0$ and $6T_0=R(0)-1$, which is the claim.

By \cref{thm:reduction}, $\kappa_3=p\sum_{n\in\F}T_n(T_n-1)$. Put $u=p-\chi$. For $n\ne0$, $T_n=(u-6)/6$ when $\varepsilon(n)=1$ and $T_n=u/6$ when $\varepsilon(n)=-1$, and each case occurs for $(p-1)/2$ values of $n$. Thus
\[
\sum_{n\ne0}T_n(T_n-1)=\frac{p-1}2\Bigl[\frac{(u-6)(u-12)}{36}+\frac{u(u-6)}{36}\Bigr]=\frac{(p-1)(u-6)^2}{36}.
\]
If $p\equiv2\pmod 3$ then $\chi=-1$, $u=p+1$ and $T_0=0$, so $\kappa_3=p(p-1)(p-5)^2/36$. If $p\equiv1\pmod 3$ then $\chi=1$, $u=p-1$, $T_0=(p-1)/3$ and
\[
\kappa_3=p(p-1)\Bigl[\frac{(p-7)^2}{36}+\frac{p-4}{9}\Bigr]=\frac{p(p-1)(p^2-10p+33)}{36}.\qedhere
\]
\end{proof}

\begin{corollary}\label{cor:positive}
$\kappa_2(p)>0$ for $p\ge5$, $\kappa_3(p)>0$ for $p\ge7$, and $\kappa_3(5)=0$, $\kappa_2(3)=0$. Hence $A_{p-1}^{(2)}$ has minimal norm $4$ and kissing number $p(p-1)(p-3)/4$ for $p\ge5$, and $A_{p-1}^{(3)}$ has minimal norm $6$ and kissing number given by \cref{thm:closed} for $p\ge7$.
\end{corollary}

\begin{proof}
Immediate from \cref{thm:closed} and \cref{thm:shell}; for $p=7$ the second formula gives $7\cdot6\cdot12/36=14$.
\end{proof}

\begin{proposition}\label{prop:composite}
Let $N\ge5$ be any integer and $\Lambda_2(N)=\{x\in\Z^N:\sum_jx_j=0,\ \sum_jjx_j\equiv0\pmod N\}$ (the lattice $(X-1)^2\Z[X]/(X^N-1)$ in the coordinates $x_j$ of $X^j$). Its minimal norm is $4$ and its kissing number is
\[
\frac{N(N-1)(N-3)}4\ (N\text{ odd}),\qquad \frac{N(N-2)^2}4\ (N\text{ even}).
\]
\end{proposition}

\begin{proof}
A nonzero $x\in\Lambda_2(N)$ has $\sum x_j=0$, hence even norm. Norm $2$ means $x=e_a-e_b$ with $a\ne b$, but then $\sum jx_j=a-b\not\equiv0$ modulo $N$ for $a,b\in\{0,\dots,N-1\}$. A vector of norm $4$ with sum $0$ has four entries $\pm1$, two of each sign ($x_j=\pm2$ would be the only nonzero entry or force norm $\ge8$ with sum $0$), i.e.\ $x=e_a+e_b-e_c-e_d$ with $a+b\equiv c+d\pmod N$ and $\{a,b\}\cap\{c,d\}=\emptyset$. If $\{a,b\}$ and $\{c,d\}$ are distinct $2$-subsets of $\Z/N$ with equal sum and share an element, the other elements coincide, so they are equal; hence the vectors of norm $4$ correspond to ordered pairs of distinct $2$-subsets of $\Z/N$ with equal sum. For a residue $s$ let $r(s)$ be the number of $2$-subsets with sum $s$: the ordered pairs $(a,b)$ with $a+b\equiv s$ number $N$, of which $2$ have $a=b$ if $N$ is even and $s$ is even and $1$ if $N$ is odd; so $r(s)=(N-1)/2$ for odd $N$, $r(s)=(N-2)/2$ for even $s$ and $N/2$ for odd $s$ when $N$ is even. The kissing number $\sum_sr(s)(r(s)-1)$ equals $N\frac{N-1}2\frac{N-3}2$ for odd $N$ and $\frac N2\frac{N-2}2\frac{N-4}2+\frac N2\frac N2\frac{N-2}2=\frac{N(N-2)^2}4$ for even $N$. It is positive for $N\ge5$.
\end{proof}

This agrees with \cref{thm:closed} for prime $N=p$, and with the enumeration of all vectors of norm $4$ for $N=6,8,9,10$, which gives $24,72,108,160$; the formulas were also compared with the subset count for all $5\le N\le79$.

The expansions are $\kappa_2=\frac{p^3-4p^2+3p}{4}$ and $\kappa_3=\frac{p^4-11p^3+O(p^2)}{36}$ in both residue classes, and $2m^2-3m+2$ equals $4$ and $11$ for $m=2,3$, in agreement with \cref{thm:main}.

\section{The second-order term}\label{sec:asymptotic}

\subsection{Exponential sums}

Let $\psi(y)=\e^{2\pi iy/p}$. For $t=(t_1,\dots,t_{m-1})\in\F^{m-1}$ put
\[
f_t(y)=\sum_{k=1}^{m-1}t_ky^k,\qquad S_t(w)=\sum_{y\in\F}\psi\bigl(w f_t(y)\bigr),\qquad S_t=S_t(1),
\]
so that $S_t(-1)=\overline{S_t}$.

\begin{lemma}\label{lem:orth}
Let $w_1,\dots,w_r$ be integers with $1\le|w_i|\le m<p$ and $\mathcal N(w)=\#\{y\in\F^r:\ \sum_iw_iy_i^k=0,\ 1\le k\le m-1\}$. Then
\[
\mathcal N(w)=p^{-(m-1)}\sum_{t\in\F^{m-1}}\prod_{i=1}^rS_t(w_i)
\quad\text{and}\quad
\bigl|\mathcal N(w)-p^{\,r-m+1}\bigr|\le(m-2)^r\,p^{r/2}.
\]
\end{lemma}

\begin{proof}
For $z\in\F^{m-1}$, $\sum_{t\in\F^{m-1}}\psi(\sum_kt_kz_k)=p^{m-1}[z=0]$. Apply it to $z_k=\sum_iw_iy_i^k$ and sum over $y$: $\psi(\sum_kt_kz_k)=\prod_i\psi(w_if_t(y_i))$. This gives the identity. The term $t=0$ equals $p^r/p^{m-1}$. For $t\ne0$ let $d\in[1,m-1]$ be the degree of $f_t$; since $0<|w_i|<p$, $w_if_t$ has degree $d$ too. If $d=1$ then $S_t(w_i)=0$. If $d\ge2$, Weil's bound \cite{Weil}, \cite[Thm.~5.38]{LN} gives $|S_t(w_i)|\le(d-1)\sqrt p\le(m-2)\sqrt p$. So the sum over $t\ne0$ is at most $p^{-(m-1)}(p^{m-1}-1)\bigl((m-2)\sqrt p\bigr)^r$.
\end{proof}

Let $W_m(p)$ be the number of $(a,b)\in\F^m\times\F^m$ with $\sum_ia_i^k=\sum_ib_i^k$ for $1\le k\le m-1$, i.e.\ $W_m=\mathcal N(1^m,(-1)^m)$; by \cref{lem:orth}
\begin{equation}\label{eq:W}
W_m(p)=p^{-(m-1)}\sum_{t\in\F^{m-1}}|S_t|^{2m}.
\end{equation}

\subsection{From $W_m$ to $\kappa_m$}

Let $D_m(p)$ be the number of $(a,b)$ counted by $W_m$ in which the $a_i$ are pairwise distinct and the $b_i$ are pairwise distinct.

\begin{proposition}\label{prop:D}
$\kappa_m(p)=D_m(p)/(m!)^2-\binom pm$. Moreover, for $2\le m<p$,
\[
\bigl|D_m(p)-W_m(p)+m(m-1)p^m\bigr|\le C_m\,p^{m-1/2},
\]
with $C_m=m(m-1)(m-2)^{2m-1}+\binom{m(m-1)}2\bigl(1+(m-2)^{2m-2}\bigr)$.
\end{proposition}

\begin{proof}
Each pair of $m$-subsets $(P,N)$ (equal or not) with equal $p_k$ for $1\le k\le m-1$ corresponds to exactly $(m!)^2$ ordered tuples $(a,b)$ counted by $D_m$. By \cref{lem:newton} the pairs with equal $p_k$ are the pairs with equal $e_k$, $k\le m-1$. The pairs with $P=N$ number $\binom pm$; the others form $\bk_m(p)$. This proves the first statement.

For the second, let $E^a_{ij}$ ($1\le i<j\le m$) be the set of solutions with $a_i=a_j$ and $E^b_{ij}$ those with $b_i=b_j$; then $W_m-D_m=|\bigcup E|$. There are $m(m-1)$ events. The intersection of a nonempty family of events is the set of solutions of the system in which the variables are identified according to the partition generated by the equalities; if the blocks are $y_1,\dots,y_r$ with multiplicities $c_i\in[1,m]$ and signs $+$ for $a$-blocks, $-$ for $b$-blocks, the system reads $\sum_i\pm c_iy_i^k=0$, so its number of solutions is $\mathcal N(w)$ with $w_i=\pm c_i$ and $r$ blocks. For a single event $r=2m-1$; for two distinct events $r\le2m-2$ (two distinct equalities each remove one variable, and distinct pair events impose independent identifications). \Cref{lem:orth} gives $|E|=p^m+\theta(m-2)^{2m-1}p^{m-1/2}$ for single events with $|\theta|\le1$ and $|E\cap E'|\le p^{m-1}+(m-2)^{2m-2}p^{m-1}$ for pairs. By the Bonferroni inequalities $\sum|E|-\sum_{E\ne E'}|E\cap E'|\le|\bigcup E|\le\sum|E|$, where the second sum is over unordered pairs of events. The claim follows.
\end{proof}

\begin{theorem}\label{thm:weil}
For every $m\ge2$ and every prime $p>m$,
\[
\Bigl|\kappa_m(p)-\frac{p^{m+1}}{(m!)^2}\Bigr|\le B_m\,p^m,\qquad B_m=\frac{(m-2)^{2m}+m(m-1)\bigl(1+(m-2)^{2m-1}\bigr)}{(m!)^2}+\frac1{m!}.
\]
In particular $\kappa_m(p)>0$ for $p>(m-2)^{2m}+m(m-1)\bigl(1+(m-2)^{2m-1}\bigr)+m!$, and then $A_{p-1}^{(m)}$ has minimal norm $2m$.
\end{theorem}

\begin{proof}
\Cref{lem:orth} with $r=2m$ gives $|W_m-p^{m+1}|\le(m-2)^{2m}p^m$. By \cref{prop:D}, $D_m=W_m-U$ where $U=|\bigcup E|$ satisfies $0\le U\le\sum|E|\le m(m-1)\bigl(p^m+(m-2)^{2m-1}p^{m-1/2}\bigr)\le m(m-1)\bigl(1+(m-2)^{2m-1}\bigr)p^m$. Since $\kappa_m=D_m/(m!)^2-\binom pm$ and $0\le\binom pm\le p^m/m!$, we obtain $\kappa_m\le W_m/(m!)^2\le(p^{m+1}+(m-2)^{2m}p^m)/(m!)^2$ and $\kappa_m\ge(W_m-U)/(m!)^2-p^m/m!\ge\bigl(p^{m+1}-(m-2)^{2m}p^m-U\bigr)/(m!)^2-p^m/m!$. If $p^{m+1}/(m!)^2>B_mp^m$ the lower bound is positive, and $\kappa_m>0$ gives the statement on the minimal norm by \cref{thm:shell}.
\end{proof}

For $m=3,\dots,8$ the threshold in \cref{thm:weil} is $19$, $1828$, $452\,849$, $1.4\cdot10^{8}$, $5.7\cdot10^{10}$, $2.9\cdot10^{13}$. It is far from the true largest prime with $\kappa_m(p)=0$ (\cref{tab:zeros}), but it holds for every $m$ and uses only Weil's bound. The bound shows $\kappa_m(p)=\bigl(1+O(m^{2m}/p)\bigr)p^{m+1}/(m!)^2$ uniformly in $m$ and $p$.

\subsection{Random matrix input}

For $l\ge2$ and a prime $p>l$ the group $G_l(p)=(1+X\F[X])/(1+X^l\F[X])$ is isomorphic to $(\F^{l-1},+)$ via the truncated logarithm $\log(1-yX)=-\sum_{k<l}y^kX^k/k$; the characters of $G_l(p)$ are $\Lambda_u(g)=\psi\bigl(\sum_{k=1}^{l-1}u_kL_k(g)\bigr)$, $u\in\F^{l-1}$, where $\log g=\sum_kL_k(g)X^k$. Then $\Lambda_u(1-yX)=\psi(-\sum_ku_ky^k/k)$, so with $u_k=-kt_k$ we get $\sum_{y\in\F}\Lambda_u(1-yX)=S_t$. The character is primitive (nontrivial on $1+X^{l-1}\F[X]$) iff $t_{l-1}\ne0$.

\begin{theorem}[Katz {\cite[Thm.~1.2]{Katz}}; see also {\cite{KR,Rodgers}}]\label{thm:katz}
Fix $l\ge5$. For each prime $p>l$ and each $t\in\F_p^{l-1}$ with $t_{l-1}\ne0$ there is a unitary matrix $\theta_t\in U(l-2)$, well defined up to conjugacy, with $S_t=-\sqrt p\,\Tr\theta_t$, and as $p\to\infty$ the conjugacy classes $\{\theta_t\}$ become equidistributed in the space of conjugacy classes of $PU(l-2)$: for every continuous function $\Phi$ on $U(l-2)$ invariant under conjugation and under multiplication by scalars of modulus one,
\[
\frac1{p^{l-2}(p-1)}\sum_{t_{l-1}\ne0}\Phi(\theta_t)\longrightarrow\int_{U(l-2)}\Phi(U)\,dU .
\]
\end{theorem}

Here $-\sqrt p\,\theta_t$ is the Frobenius acting on $H^1_c(\mathbb A^1,\mathcal L_{\Lambda}(1-yX))$, which has dimension $l-2$ and is pure of weight $1$ for primitive $\Lambda$; the first coefficient of its $L$-function is $S_t$. For the function $\Phi(U)=|\Tr U|^{2m}$ the invariance under scalars is automatic and the integral over $PU(l-2)$ equals the integral over $U(l-2)$.

\begin{theorem}[Rains {\cite{Rains}}]\label{thm:rains}
For $r\ge1$ and $m\ge1$, $\displaystyle\int_{U(r)}|\Tr U|^{2m}\,dU=\#\{\sigma\in S_m:\ \operatorname{lis}(\sigma)\le r\}$, where $\operatorname{lis}(\sigma)$ is the length of a longest increasing subsequence of $\sigma(1),\dots,\sigma(m)$.
\end{theorem}

\begin{lemma}\label{lem:lis}
For $m\ge2$, $\#\{\sigma\in S_m:\operatorname{lis}(\sigma)\le m-2\}=m!-1-(m-1)^2=:M_m$.
\end{lemma}

\begin{proof}
Exactly one permutation (the identity) has $\operatorname{lis}=m$. If $\operatorname{lis}(\sigma)=m-1$, delete one entry outside a longest increasing subsequence; the remaining $m-1$ entries increase, so $\sigma$ is obtained from the identity by moving one value $i$ to a new position $j\ne i$. For $i<j$ this gives the permutation which is the cyclic shift of the block $[i,j]$ with $\sigma(k)=k+1$ ($i\le k<j$), $\sigma(j)=i$; for $i>j$ the shift in the other direction, $\sigma(j)=i$, $\sigma(k)=k-1$ ($j<k\le i$). Conversely each such move gives a permutation different from the identity, so with $\operatorname{lis}=m-1$. For a block $[\alpha,\beta]$ of length at least $3$ the two shifts differ ($\sigma(\alpha)=\alpha+1$ against $\sigma(\alpha)=\beta$), and different blocks give different permutations since the block is the set of non-fixed points; for blocks of length $2$ both shifts equal the adjacent transposition. The number of blocks of length $\ge3$ is $\binom m2-(m-1)$ and of length $2$ is $m-1$, so the count is $2\bigl(\binom m2-(m-1)\bigr)+(m-1)=m(m-1)-(m-1)=(m-1)^2$. (This is also the Robinson--Schensted count $(f^{(m-1,1)})^2$.)
\end{proof}

For $m=5,6,7,8$ the numbers are $M_m=103,\,694,\,5003,\,40270$. (For $m=3$, $M_3=1=\int_{U(1)}|z|^6$; for $m=4$, $M_4=14$.)

\subsection{The theorem}

\begin{proposition}\label{prop:W}
For every fixed $m\ge5$, $W_m(p)=p^{m+1}+M_m\,p^m+o(p^m)$ as $p\to\infty$.
\end{proposition}

\begin{proof}
Use \eqref{eq:W} and split $t$ into three classes. For $t=0$, $|S_0|^{2m}=p^{2m}$ and the contribution is $p^{m+1}$. For $t\ne0$ with $t_{m-1}=0$ there are fewer than $p^{m-2}$ vectors, each with $|S_t|\le(m-2)\sqrt p$ (the degree of $f_t$ is between $1$ and $m-2$), so the contribution is at most $p^{-(m-1)}p^{m-2}(m-2)^{2m}p^m=O(p^{m-1})$. For $t_{m-1}\ne0$, \cref{thm:katz} with $l=m$ gives $|S_t|^{2m}=p^m|\Tr\theta_t|^{2m}$, and
\[
p^{-(m-1)}\sum_{t_{m-1}\ne0}|S_t|^{2m}=p^{-(m-1)}\,p^m\,p^{m-2}(p-1)\Bigl(\int_{U(m-2)}|\Tr U|^{2m}dU+o(1)\Bigr)=p^m\bigl(M_m+o(1)\bigr)
\]
by \cref{thm:rains} with $r=m-2$ and \cref{lem:lis}, up to a factor $1-1/p$.
\end{proof}

\begin{theorem}\label{thm:main}
For every fixed $m\ge5$, as $p\to\infty$ through the primes,
\[
\kappa_m(p)=\frac{p^{m+1}-(2m^2-3m+2)\,p^m}{(m!)^2}+o(p^m).
\]
Equivalently, $p-(m!)^2\kappa_m(p)/p^m\to2m^2-3m+2$. In particular $\kappa_m(p)>0$ for all sufficiently large $p$, and then $\Lambda_m(p)=A_{p-1}^{(m)}$ has minimal norm $2m$ and kissing number $\kappa_m(p)$.
\end{theorem}

\begin{proof}
By \cref{prop:D,prop:W}, $D_m=W_m-m(m-1)p^m+O(p^{m-1/2})=p^{m+1}+(M_m-m(m-1))p^m+o(p^m)$, and $M_m-m(m-1)=m!-2m^2+3m-2$. Since $\binom pm=p^m/m!+O(p^{m-1})$,
\[
\kappa_m(p)=\frac{p^{m+1}+(m!-2m^2+3m-2)p^m}{(m!)^2}-\frac{p^m}{m!}+o(p^m)=\frac{p^{m+1}-(2m^2-3m+2)p^m}{(m!)^2}+o(p^m).
\]
For $p>2m^2-3m+2$ and $p$ large the right side is positive; apply \cref{thm:shell}.
\end{proof}

\begin{remark}\label{rem:why}
The constant splits as $2m^2-3m+2=m(m-1)+\bigl[1+(m-1)^2\bigr]$. The term $m(m-1)$ removes the tuples with a repeated entry in $a$ or in $b$ (\cref{prop:D}). The term $1+(m-1)^2$ is the number of permutations of $m$ letters with a longest increasing subsequence of length $m$ or $m-1$, which a unitary group of rank $m-2$ cannot realize (\cref{lem:lis}). The $m!$ of the diagonal solutions $b=\sigma(a)$, which is present in $M_m=m!-1-(m-1)^2$, cancels against the subtraction of the pairs $P=N$, that is of $\binom pm\sim p^m/m!$ after division by $(m!)^2$.
\end{remark}

\begin{remark}\label{rem:cases}
In Katz's notation the ring is $k[X]/(X^{n+1})$, the primitive even characters correspond to $t$ of full degree, and the unitary group is $U(n-1)$. Our group $G_l(p)=(1+X\F[X])/(1+X^l\F[X])$ with $l=m$ is the quotient by $1+X^{n+1}$ with $n+1=m$, that is $n=m-1$ and $\dim U(n-1)=m-2$; the condition $n\ge4$ of the theorem is $m\ge5$. The $L$-function of a primitive character then has degree $n-1=m-2$, which is the rank of the unitary group in \cref{thm:rains}. For $m=2,3$ the exact formulas of \cref{thm:closed} give the same expansion, and for $m=4$ ($n=3$, outside the range used here) the computed values (\cref{tab:delta}) approach $22=2\cdot16-12+2$. Only the qualitative equidistribution is used here; Katz's theorem is proved through Deligne's equidistribution theorem, which gives a rate for a fixed continuous function, so that the error $o(p^m)$ can be made explicit in terms of the conductor of the sheaf; we do not need it.
\end{remark}

\section{Implementation and verification}\label{sec:impl}

The program \code{craig_kissing.c} implements \cref{alg:main} in C with 64-bit arithmetic for the table of powers and 128-bit accumulation of the sum. It is invoked as \code{./craig_kissing m p} and prints $\kappa_m(p)$. The loops over $a_{k_0+1},\dots,a_{m-1}$ are written as a recursion; the innermost level fills the counter array described in \cref{alg:main}. The comparison programs are \code{naive.c}, which enumerates all $m$-subsets of $\F$ and tabulates the vector $(p_1,\dots,p_{m-1})$ in an array of $p^{m-1}$ counters (this is \cref{prop:count} read literally), and \code{shell_brute.c}, which enumerates all vectors of $\Z^p$ of norm at most $2m$ with a depth-first search and tests the defining congruences of $\Lambda_m(p)$; the latter does not use \cref{thm:shell}.

\subsection{What was checked}

\begin{enumerate}[nosep]
\item \Cref{thm:shell}: for $(m,p)\in\{(2,5),(2,7),(2,11),(3,7),(3,11),(3,13)\}$ the enumeration in \code{shell_brute.c} finds no nonzero vector of $\Lambda_m(p)$ of norm below $2m$, and the number of vectors of norm $2m$ is $10,42,220,14,110,312$, equal to $\kappa_m(p)$.
\item \Cref{alg:main} agrees with \code{naive.c} for $m=2,3,4$ and all primes $5\le p\le23$, and for $(m,p)\in\{(5,17),(5,23),(5,29),(6,19),(6,29)\}$; it agrees with an independent Python implementation (subset enumeration with a dictionary) for $m=2,3,4$ and $p\le23$.
\item \Cref{thm:closed}: the formula for $m=3$ agrees with \cref{alg:main} for all $428$ primes $7\le p\le2999$; the formula for $m=2$ agrees for all primes $5\le p\le47$.
\item \Cref{prop:W} in small cases: the numbers $W_m(p)$ computed by tabulating the moment vectors of all $p^m$ tuples are $W_2=p^3$ for all primes $5\le p\le59$; $W_3=p^4+p^3-p^2$ for all primes $5\le p\le59$; $W_4=p^5+14p^4-34p^3+20p^2$ for all primes $7\le p\le53$. The coefficients $1$ and $14$ of $p^m$ are $M_3$ and $M_4$.
\end{enumerate}

\subsection{Running time}

\begin{table}[h]
\centering
\caption{Running time in seconds on one core (gcc \code{-O2}, one 3\,GHz-class core). ``Table'' is the enumeration of all $m$-subsets with a table of moment vectors, ``orbits'' is \cref{alg:main}.}\label{tab:time}
\begin{tabular}{rrrrr}
\toprule
$m$ & $p$ & table & orbits & speed-up\\
\midrule
$5$ & $41$ & $0.045$ & $0.002$ & $22$\\
$5$ & $61$ & $0.469$ & $0.004$ & $117$\\
$6$ & $41$ & $1.083$ & $0.019$ & $57$\\
$6$ & $53$ & $4.652$ & $0.049$ & $95$\\
\bottomrule
\end{tabular}
\qquad
\begin{tabular}{rrr}
\toprule
$m$ & $p$ & orbits\\
\midrule
$4$ & $10007$ & $0.97$\\
$5$ & $401$ & $0.45$\\
$6$ & $163$ & $5.9$\\
$7$ & $89$ & $50$\\
\bottomrule
\end{tabular}
\end{table}

The table method needs $p^{m-1}$ counters ($29$ million entries at $m=6$, $p=29$) and its time grows like $p^m$; the orbit method grows like $p^{m-2}$. The observed growth of the orbit method matches \cref{thm:algorithm}: for $m=4$ the time at $p=10007$ is $0.97$ s and at $p=5003$ it is $0.22$ s, a ratio $4.4\approx2^2$; for $m=6$ the ratio of the times at $p=163$ and $p=101$ is $6.9\approx(163/101)^4=6.8$.

\section{Results}\label{sec:results}

\subsection{Values}

\Cref{tab:values} in \cref{app:values} lists $\kappa_m(p)$ for $2\le m\le6$ and every prime $5\le p\le101$. The sequences $n\mapsto\kappa_m(p_n)$ are integer sequences indexed by the prime $p_n$; the beginning of the sequence for $m=2$ is $10,42,220,390,952,1368,2530,5278,6510,11322,15580,18060,23782$ (primes $5,\dots,47$), for $m=3$ it is $0,14,110,312,1088,1938,4554,12992,17670,38184,59040,72842,105938$ (primes $5,\dots,47$), for $m=4$ it is $0,0,0,78,476,1368,4048,15834,23250,63936,115210,148092,244306$ and for $m=5$ (primes $7,\dots,47$) it is $0,22,0,0,342,1012,11368,15810,58608,122016,173376,309166$.

\subsection{Zeros}

\Cref{rem:zero} lists the primes $p>m$ with $\kappa_m(p)=0$. A complete scan gives:

\begin{table}[h]
\centering
\caption{Primes $p>m$ with $\kappa_m(p)=0$, found by a scan up to the bound $B_m$ (all primes in $(m,B_m]$ were tested).}\label{tab:zeros}
\begin{tabular}{rll}
\toprule
$m$ & primes with $\kappa_m(p)=0$ & $B_m$\\
\midrule
$2$ & $3$ & $200$\\
$3$ & $5$ & $200$\\
$4$ & $5,7,11$ & $200$\\
$5$ & $7,13,17$ & $150$\\
$6$ & $7,11,17$ & $97$\\
$7$ & $11,13,17,19,23$ & $61$\\
$8$ & $11,13,19,23,29$ & $43$\\
\bottomrule
\end{tabular}
\end{table}

For these primes the minimal norm of $A_{p-1}^{(m)}$ is larger than $2m$; for the other primes in the range it equals $2m$ by \cref{thm:shell}. The pairs with $m$ close to $p/2$ behave irregularly: for instance $\kappa_5(11)=22$ although $\kappa_5(13)=\kappa_5(17)=0$.

\subsection{Comparison with the best known kissing numbers}

The kissing numbers $\kappa_m(p)>0$ of $A_{p-1}^{(m)}$ in dimension $n=p-1$ are far from the records. The largest value over $m$ is attained at $m=2$ for $p=13,17,19,23$: $\kappa_2=390,952,1368,2530$ in dimensions $12,16,18,22$, against the best known kissing numbers $840$, $4320$, $7398$, $49896$ of lattices and non-lattice packings in these dimensions. The Craig lattices are of interest because of their exactly computable shells and not as packings with large kissing number.

\subsection{The second-order term against the data}

Put $\Delta_m(p)=p-(m!)^2\kappa_m(p)/p^m$. By \cref{thm:main} (and \cref{thm:closed} for $m\le3$), $\Delta_m(p)\to c_m=2m^2-3m+2$. \Cref{tab:delta} shows $\Delta_m(p)$ for selected primes.

\begin{table}[h]
\centering
\caption{The quantity $\Delta_m(p)=p-(m!)^2\kappa_m(p)/p^m$, which tends to $c_m=2m^2-3m+2$.}\label{tab:delta}
\begin{tabular}{rrrr}
\toprule
$m$ & $c_m$ & $p$ & $\Delta_m(p)$\\
\midrule
$3$ & $11$ & $601$ & $10.929$\\
 & & $1327$ & $10.968$\\
 & & $2999$ & $10.988$\\
$4$ & $22$ & $4391$ & $21.956$\\
 & & $6553$ & $21.970$\\
 & & $10099$ & $21.982$\\
$5$ & $37$ & $359$ & $35.399$\\
 & & $659$ & $36.135$\\
 & & $1097$ & $36.510$\\
$6$ & $56$ & $73$ & $40.037$\\
 & & $151$ & $47.872$\\
 & & $311$ & $51.872$\\
$7$ & $79$ & $41$ & $32.658$\\
 & & $59$ & $45.657$\\
 & & $89$ & $53.696$\\
$8$ & $106$ & $31$ & $29.227$\\
 & & $41$ & $38.997$\\
\bottomrule
\end{tabular}
\end{table}

For $m=3,4,5$ the values approach $c_m$ monotonically from below to within $0.012$, $0.018$ and $0.49$ at the largest primes computed; for $m=3$ the exact formula gives $c_3-\Delta_3(p)=O(1/p)$. For $m\ge6$ the computed range is below the scale on which $p\gg c_m$ and the quantity is still far from its limit, which is expected because the next term of the expansion is of relative size $c_m'/p$ with $c_m'$ of the order of $m^4$.

\subsection{The constants}

\begin{table}[h]
\centering
\caption{The constants $M_m=m!-1-(m-1)^2$ (second coefficient of $W_m$) and $c_m=2m^2-3m+2=m(m-1)+1+(m-1)^2$ (second coefficient of $\kappa_m$, in units of $p^m/(m!)^2$ with a minus sign).}\label{tab:const}
\begin{tabular}{rrrrrrrrr}
\toprule
$m$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$\\
\midrule
$M_m$ & $0$ & $1$ & $14$ & $103$ & $694$ & $5003$ & $40270$ & $362815$\\
$c_m$ & $4$ & $11$ & $22$ & $37$ & $56$ & $79$ & $106$ & $137$\\
$(m!)^2$ & $4$ & $36$ & $576$ & $14400$ & $518400$ & $25401600$ & $1625702400$ & $131681894400$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Center densities}

By \cref{prop:det} and \cref{thm:shell}, $A_{p-1}^{(m)}$ has center density $(m/2)^{(p-1)/2}p^{-(m-1/2)}$ whenever $\kappa_m(p)>0$; for instance $A_{12}^{(3)}$ ($p=13$, $m=3$, $\kappa_3(13)=312$) has $\delta=1.5^{6}/13^{5.5}\approx 8.5\cdot10^{-6}$.

\subsection{The numbers $W_m(p)$}

The values in item 4 of the verification suggest that $W_m(p)$ is a polynomial in $p$ for every $m$ and all primes $p>m$, with leading terms $p^{m+1}+M_mp^m$; \cref{prop:W} proves the leading terms for $m\ge5$ and the computed polynomials for $m=3,4$ have exactly the coefficients $M_3=1$, $M_4=14$. The polynomiality itself is not used and is not proved here.

\section{Discussion}\label{sec:discussion}

\paragraph{Relation to earlier work.} The identification of the minimal vectors of $A_{p-1}^{(m)}$ with pairs of equal-moment subsets and the algorithm with running time $\tilde O(p^{m-2})$ are in \cite{DNR}, where the exact formulas for $m=3,4$ attributed to Bacher and the main term $p^{m+1}/(m!)^2$ are also discussed. The reduction of \cref{thm:reduction} to the fibre counts $N(a)$ of a one-parameter family of polynomials with a free constant term, the orbit weights of \cref{lem:orbit}, the proofs of the closed forms for $m\le3$ via a conic over $\F_p$ (the formula for $m=3$ is due to Bacher, as reported in \cite{DNR}; the proof given here is independent), and the proof of the second-order term through Katz's and Rains's theorems are given here.

\paragraph{Where the constant comes from.} In the language of function fields, $\kappa_m(p)+\binom pm$ is the second moment $\sum_e\mu(e)^2$ of the number of split polynomials in the ``short interval'' of degree-$m$ monic polynomials with prescribed top $m-1$ coefficients; the main term is the square of the mean value $p$, and the second-order term is the variance, which Keating--Rudnick-type arguments evaluate through a random-matrix model. The relevant group is $U(m-2)$, so the variance is $m!-1-(m-1)^2$ in units of $p^m$ and not $m!$ as for a model of rank $\ge m$; this is why $2m^2-3m+2$ is a polynomial in $m$ although $M_m$ grows like $m!$.

\paragraph{Open problems.}
\begin{enumerate}[nosep]
\item The case $m=4$ is outside \cref{thm:katz} as quoted, so \cref{thm:main} does not cover it; the data in \cref{tab:delta} give the limit $22$. An exact formula for $m=4$ is due to Bacher \cite{DNR} and is not reproduced or re-derived here. Our values $\kappa_4(p)$ do not fit a quasi-polynomial of degree $5$ in the residue classes tested (moduli $3,4,5,8,12,24$); this suggests that the formula involves arithmetic terms beyond a simple residue-class dependence; a self-contained derivation of it from \cref{thm:reduction}, and an exact formula for $m=5$, remain to be done.
\item A proof that $W_m(p)$ is a polynomial in $p$ for $p>m$, and its coefficients; the coefficients of $p^{m+1},p^m$ are $1,M_m$, and for $m=4$ the full polynomial is $p^5+14p^4-34p^3+20p^2$.
\item An algorithm for $\kappa_m(p)$ faster than $\Theta(p^{m-2})$; the algorithm above has to evaluate about $p^{m-2}$ fibre sizes, and an output-sensitive method would have to count the classes $\sum_aN(a)(N(a)-1)$ without listing them.
\end{enumerate}

\section{Conclusion}\label{sec:conclusion}

The number of vectors of norm $2m$ in Craig's lattice $A_{p-1}^{(m)}$, which is its kissing number whenever it is positive (for all large $p$), equals the number of ordered pairs of distinct $m$-subsets of $\F_p$ with the same $e_1,\dots,e_{m-1}$. It is computed in $O(mp^{m-2})$ operations and $O(p)$ memory; it has the closed forms $p(p-1)$, $p(p-1)(p-3)/4$ and the two forms for $m=3$; and for each fixed $m\ge5$ it equals $\bigl(p-2m^2+3m-2\bigr)p^m/(m!)^2+o(p^m)$.

\appendix
\section{Table of values}\label{app:values}

\begin{table}[h]
\centering
\caption{$\kappa_m(p)$ for $2\le m\le6$ and primes $5\le p\le101$; ``--'' marks $p\le m$.}\label{tab:values}
\small
\begin{tabular}{rrrrrr}
\toprule
$p$ & $m=2$ & $m=3$ & $m=4$ & $m=5$ & $m=6$\\
\midrule
5 & 10 & 0 & 0 & -- & -- \\
7 & 42 & 14 & 0 & 0 & 0 \\
11 & 220 & 110 & 0 & 22 & 0 \\
13 & 390 & 312 & 78 & 0 & 26 \\
17 & 952 & 1\,088 & 476 & 0 & 0 \\
19 & 1\,368 & 1\,938 & 1\,368 & 342 & 114 \\
23 & 2\,530 & 4\,554 & 4\,048 & 1\,012 & 506 \\
29 & 5\,278 & 12\,992 & 15\,834 & 11\,368 & 2\,842 \\
31 & 6\,510 & 17\,670 & 23\,250 & 15\,810 & 11\,470 \\
37 & 11\,322 & 38\,184 & 63\,936 & 58\,608 & 28\,860 \\
41 & 15\,580 & 59\,040 & 115\,210 & 122\,016 & 72\,980 \\
43 & 18\,060 & 72\,842 & 148\,092 & 173\,376 & 127\,624 \\
47 & 23\,782 & 105\,938 & 244\,306 & 309\,166 & 283\,222 \\
53 & 34\,450 & 176\,384 & 471\,276 & 713\,804 & 713\,804 \\
59 & 47\,908 & 277\,182 & 848\,656 & 1\,519\,368 & 1\,762\,330 \\
61 & 53\,070 & 319\,640 & 1\,008\,330 & 1\,849\,032 & 2\,233\,210 \\
67 & 70\,752 & 473\,154 & 1\,662\,672 & 3\,515\,490 & 4\,858\,304 \\
71 & 84\,490 & 601\,370 & 2\,276\,260 & 5\,196\,632 & 7\,663\,740 \\
73 & 91\,980 & 676\,272 & 2\,650\,338 & 6\,112\,728 & 9\,622\,860 \\
79 & 117\,078 & 938\,678 & 4\,011\,462 & 10\,426\,104 & 17\,498\,026 \\
83 & 136\,120 & 1\,150\,214 & 5\,186\,172 & 14\,313\,018 & 25\,924\,054 \\
89 & 168\,388 & 1\,535\,072 & 7\,497\,182 & 22\,391\,688 & 44\,614\,988 \\
97 & 218\,832 & 2\,191\,424 & 11\,833\,224 & 38\,803\,104 & 85\,406\,560 \\
101 & 247\,450 & 2\,585\,600 & 14\,604\,600 & 50\,710\,080 & 116\,705\,500 \\
\bottomrule
\end{tabular}
\end{table}

\section{The characters of the Witt group and the sums $S_t$}\label{app:witt}

Let $l\ge2$, $p>l$ and $G=(1+X\F[X])/(1+X^l\F[X])$, a finite abelian group of order $p^{l-1}$. The truncated logarithm $\log g=\sum_{k=1}^{l-1}(-1)^{k-1}(g-1)^k/k$ and exponential are mutually inverse bijections between $G$ and $X\F[X]/X^l\F[X]$ because all denominators $k<l$ are units modulo $p$; they turn the product of $G$ into the sum, since $\log(gh)=\log g+\log h$ is a polynomial identity over $\Z[1/(l-1)!]$ in truncated power series. Hence $G\cong(\F^{l-1},+)$ and each character of $G$ has the form $\Lambda_u(g)=\psi(\sum_ku_kL_k(g))$ with $\log g=\sum_kL_k(g)X^k$ and $u\in\F^{l-1}$. For $g=1-yX$, $\log g=-\sum_ky^kX^k/k$ so $\Lambda_u(1-yX)=\psi(-\sum_{k<l}u_ky^k/k)$. The substitution $u_k=-kt_k$ gives $\Lambda_u(1-yX)=\psi(f_t(y))$, so $\sum_{y\in\F}\Lambda_u(1-yX)=S_t$, and $t\mapsto u$ is a bijection of $\F^{l-1}$. The subgroup $1+X^{l-1}\F[X]/(1+X^l\F[X])$ is the set of $g=1+cX^{l-1}$, with $L_{l-1}(g)=c$ and $L_k(g)=0$ for $k<l-1$, so $\Lambda_u$ is nontrivial on it iff $u_{l-1}\ne0$ iff $t_{l-1}\ne0$: primitive characters correspond to the vectors $t$ of full degree $l-1$. Katz's theorem concerns exactly these characters and the exponential sums over $\mathbb A^1$ of the Kummer-type sheaf attached to $\Lambda$ and the map $y\mapsto1-yX$ \cite{Katz}; for primitive $\Lambda$ the cohomology $H^1_c$ has dimension $l-2$ and is pure of weight $1$, which is the statement $S_t=-\sqrt p\,\Tr\theta_t$ with $\theta_t\in U(l-2)$ in \cref{thm:katz}. The Weil bound $|S_t|\le(l-2)\sqrt p$ used in \cref{lem:orth} is the corresponding trivial bound $|\Tr\theta_t|\le l-2$.

\section{Source of the algorithm}\label{app:source}

The core of \code{craig_kissing.c} (the function \code{term} computes $N(a)(N(a)-1)$, the function \code{walk} enumerates the free coefficients, the main routine applies the orbit weights of \cref{lem:orbit}):
\begin{small}
\begin{verbatim}
static i128 term(void) {
    memset(cnt, 0, sizeof(int) * p);
    int n = 0;
    for (int x = 0; x < p; x++) {
        u64 v = pw[m][x];
        for (int k = 2; k < m; k++) v += (u64)coef[k] * pw[m - k][x];
        int c = ++cnt[v % p];
        if (c == m) n++;
        else if (c == m + 1) n--;
    }
    return (i128)n * (n - 1);
}

static void walk(int k, i128 weight) {
    if (k == m) { total += weight * term(); return; }
    for (int v = 0; v < p; v++) { coef[k] = v; walk(k + 1, weight); }
}

    total = term();
    for (int k0 = 2; k0 < m; k0++) {
        int d = gcd(k0, p - 1);
        u64 gi = 1;
        for (int i = 0; i < d; i++) {
            for (int k = 2; k < k0; k++) coef[k] = 0;
            coef[k0] = (int)gi;
            walk(k0 + 1, (i128)((p - 1) / d));
            gi = gi * g % p;
        }
    }
    print128(total * p);
\end{verbatim}
\end{small}

\section{Reproducing the computations}\label{app:repro}

The repository \url{https://github.com/marik-11/craig_kissing_numbers} contains the following files.
\begin{itemize}[nosep]
\item \code{craig_kissing.c}: \cref{alg:main}; compiled with \code{gcc -O2} and run as \code{./craig_kissing 4 10007}.
\item \code{naive.c}: enumeration of all $m$-subsets with a table of moment vectors (\cref{prop:count}).
\item \code{shell_brute.c}: enumeration of the vectors of $\Lambda_m(p)$ of norm $\le2m$ by depth-first search.
\item \code{craig_kissing.py}: Python implementations of the subset enumeration, of the fibre count of \cref{thm:reduction} and of the formulas of \cref{thm:closed}, used in the checks.
\item \code{run_tables.py}: driver that produces the tables $\kappa_m(p)$ and $\Delta_m(p)$.
\item \code{k3.csv}, \dots, \code{k8.csv}: the computed values $(m,p,\kappa_m(p))$.
\end{itemize}


\end{document}